\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{tikz}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\de}{\delta}
\newcommand{\ro}{\rho}
\newcommand{\ka}{\kappa}
\newcommand{\la}{\lambda}
\newcommand{\dd}{\mathbf{d}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\dM}{M^{\dagger}}
\newcommand{\Pfor}{\PP_{\mathrm{for}}}
\newcommand{\Pseq}{\PP_{\mathrm{seq}}}
\newcommand{\Efor}{\E_{\mathrm{for}}}
\newcommand{\Eseq}{\E_{\mathrm{seq}}}
\newcommand{\edges}{m}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\allowdisplaybreaks[1]
\title{The dual of a uniform random plane map\\ with prescribed even face degrees, not almost all equal to $2$,\\ has diameter of order at most $n^{1/4}$}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Take a rooted plane map with $n$ edges, uniformly at random among all such maps with $d_c$ faces of degree $2c$ for every $c\ge1$. Its dual is a uniform rooted plane map with $d_c$ vertices of degree $2c$. We show that for every $\delta<1$ there are constants $C,c>0$, depending only on $\delta$, such that the following holds for all $n\ge1$ and all degree sequences with at most $\delta n$ vertices of degree $2$ in the dual, that is, with $d_1\le\delta n$: for all $K\ge1$, the dual has diameter larger than $Kn^{1/4}$ with probability at most $Ce^{-cK}$. This proves Conjecture 1 of arXiv:2612.48978, with an exponential tail. The degree sequence may depend on $n$ in any way. A condition on the vertices of degree $2$ is necessary. The result is an upper bound only: for some degree sequences the diameter is much smaller. The constants are not computed. The proof explores the map by layers of the dual distance towards a uniform random vertex. This exploration is a Doob transform of a Markov chain with killing, and for fixed degrees the killing rate has an exact formula. If the map has no faces of degree $2$, the expected relative change of the boundary length in one step, cut off at $1$, is at most an absolute constant times $m^{1/4}$ times the killing rate, where $m$ is the number of edges that are still unexplored. Faces of degree $2$ are treated separately. A counting argument extends the bound from a random vertex to all vertices without a logarithmic factor.
\end{abstract}

\section{Introduction}

\subsection*{Maps and their duals}
A \emph{plane map} is a finite connected graph, possibly with loops and multiple edges, embedded in the sphere and considered up to orientation-preserving homeomorphisms. The components of the complement are its \emph{faces}. The \emph{degree} of a face is the number of edge sides on its boundary, so an edge with the same face on both sides counts twice. All maps are \emph{rooted}: one oriented edge, the root, is distinguished. The face to the right of the root is the \emph{root face}. The \emph{dual} $\dM$ of a map $M$ has one vertex in every face of $M$, and for every edge of $M$ an edge that crosses it and joins the two faces on its sides. So vertices of degree $k$ in $\dM$ are faces of degree $k$ in $M$. Distances in $\dM$ are denoted by $\dist^\dagger$.

Let $\dd=(d_c)_{c\ge1}$ be a sequence of nonnegative integers with finite sum, and put
\[n=\sum_cc\,d_c,\qquad\abs\dd=\sum_cd_c .\]
Let $\MM_\dd$ be the set of rooted plane maps with $d_c$ faces of degree $2c$ for every $c$. They have $n$ edges and, by Euler's formula, $n-\abs\dd+2$ vertices. If $M$ is uniform in $\MM_\dd$, then $\dM$ is uniform among the rooted plane maps with $d_c$ vertices of degree $2c$ for every $c$.

\subsection*{The question}
Conjecture 1 of \cite{A} states: for all $\de\in[0,1)$ and $\eps>0$ there is $K>0$ such that, for all $n$ and all $\dd$ with $\sum_ccd_c=n$ and $d_1\le\de n$, the dual $\dM$ of a uniform $M\in\MM_\dd$ satisfies
\begin{equation}\label{conj}
\PP\bigl(\diam(\dM)\le Kn^{1/4}\bigr)>1-\eps .
\end{equation}
The constant $K$ must not depend on $\dd$. So the sequence can change with $n$ in any way, for example with one vertex of degree of order $n$, or with many scales of degrees at once.

\subsection*{Result}
\begin{theorem}\label{main}
For every $\de\in[0,1)$ there are $C,c>0$, depending only on $\de$, such that for all $n\ge1$, all $\dd$ with $\sum_ccd_c=n$ and $d_1\le\de n$, and all $K\ge1$, a uniform $M\in\MM_\dd$ satisfies
\[\PP\bigl(\diam(\dM)>Kn^{1/4}\bigr)\le Ce^{-cK}.\]
\end{theorem}
\noindent In particular \eqref{conj} holds, so Conjecture 1 of \cite{A} is proved, and $\E[\diam(\dM)^r]\le C(r,\de)\,n^{r/4}$ for every $r>0$.

A condition on $d_1$ is needed. Let $d_1=n-2$ and let there be one more face, of degree $4$. Without its faces of degree $2$ the map is a path with two edges, and its dual is one vertex with two loops. So $\dM$ consists of two cycles with one common vertex and $n$ edges in total, and its diameter is at least $n/2-1$.

The title uses the condition in a stronger form. If at most a share $1-\eta$ of the faces has degree $2$, with $\eta>0$, then $n\ge d_1+2(\abs\dd-d_1)\ge d_1\bigl(1+\tfrac{2\eta}{1-\eta}\bigr)$ for $\eta<1$, and the theorem applies with a $\de<1$ that depends only on $\eta$. The theorem itself needs only $d_1\le\de n$.

\medskip
\noindent\emph{Already known.}
\begin{itemize}
\item \emph{The dual in \cite{A}.} Theorem 1.1 of \cite{A} bounds the diameter of $M$ itself, between the orders $n^{1/4}$ and $\sqrt n$, under the same condition on $d_1$. For the dual, Section 6.1 of \cite{A} contains examples and the conjecture, but no general bound. The examples are the duals of trees, the duals of quadrangulations, where the order $n^{1/4}$ is implied by what is said there on the product of the two diameters, and the duals of stable Boltzmann maps with parameter $\alpha$, where the order is $n^{1-3/(2\alpha)}$ for $\alpha\in(3/2,2)$ and $\log n$ for $\alpha\in(1,3/2)$.
\item \emph{Fixed Boltzmann laws.} In a Boltzmann map each face of degree $2k$ has a weight $q_k$, and the weights do not change with the size. For such maps with a boundary of length $2\ell$ and weights of type $a$ (in the notation of \cite{Ka}), Theorem 1.4 of \cite{Ka} bounds the diameter of the dual by $C\log\ell$ with probability tending to $1$, for $a\in(3/2,2)$. The introduction of \cite{Ka} refers to \cite{BCR} for $a\in(2,5/2]$, where the order is a power of $\ell$ (the distances to the root face scale as $\ell^{a-2}$), and to \cite{Kb} for $a=2$, where the order is $(\log\ell)^2$. For infinite Boltzmann maps the growth of balls in the dual is studied in \cite{BC}. These are statements on one law at a time. They do not give a bound that is uniform in $\dd$.
\item \emph{Tools.} The exploration of a pointed map towards its marked vertex, with the two kinds of steps in Figure \ref{fig}, is the lazy peeling process of \cite[Sections 2 and 3.1]{B}. Its description as a Doob transform is in \cite[Section 3.3]{B}, for Boltzmann maps with a fixed weight sequence; there the transform uses the function $\binom{2p}p4^{-p}$, which comes from the pointed disc function \cite[Proposition 2]{B}. The function $p\binom{2p}p4^{-p}$, which appears in our transform for fixed degrees, is up to a factor the one that \cite{B} uses for infinite maps. Peeling by layers on the dual map is from \cite[Section 2.3]{BC}, there for infinite maps with one end. The bijection behind the counting formula \eqref{Z} is classical and is used as stated in \cite[Section 2.2]{A}. The way to remove the faces of degree $2$ is that of \cite[Remark 1.3]{A}; for $M$ it does not change the diameter, for $\dM$ it does.
\item \emph{New, to our knowledge:} Theorem \ref{main}; the exact killing rate for fixed degrees (Lemma \ref{kill}); the comparison \eqref{comp}, which is uniform in all degree sequences without faces of degree $2$; and the step from a random vertex to all vertices without a logarithm (Lemma \ref{all}).
\end{itemize}

\subsection*{Idea of the proof}
We explore $M$ face by face from the root face towards a uniform random vertex, and always peel an edge of the oldest layer. The number of layers bounds dual distances. This exploration is a Doob transform of an explicit Markov chain with killing. Let $p$ be half of the current boundary length and $\edges$ the number of unexplored edges. If there are no faces of degree $2$, the expected relative change of $p$ in one step, cut off at $1$, is at most an absolute constant times $\min(\sqrt p,\sqrt{\edges/p})\le\edges^{1/4}$ times the killing rate. The chain is killed only once, so the range $2^k\le\edges<2^{k+1}$ costs about $2^{k/4}$ layers at most, and the sum over $k$ is of order $n^{1/4}$. If one vertex needs many layers in this range, then at least $2^{k-1}$ vertices do. So the passage to all vertices costs no logarithm. Faces of degree $2$ only make the edges of the dual longer, by independent geometric lengths up to a conditioning.

\subsection*{Limits}
\begin{itemize}
\item Theorem \ref{main} is an upper bound only, and no lower bound is claimed. For some sequences the diameter is much smaller. The dual of a tree has only one vertex.
\item The constants are not computed. They depend on $\de$, and we do not study how.
\end{itemize}

\subsection*{How far the cited work was read}
Of \cite{A} we read the introduction, Sections 2 and 6 and parts of Sections 3 to 5. Of \cite{B} and \cite{BC} we read only the passages on peeling, and of \cite{Ka} the introduction. The results of \cite{BCR} and \cite{Kb} are quoted from \cite{Ka}. The lecture notes \cite{Cu} on peeling were not read; a version of Lemma \ref{kill}, or a bound for further fixed Boltzmann laws, may be contained there. The original papers \cite{BDG}, \cite{JS} and \cite{H} were not read again. Zenodo was searched only through the index OpenAlex.

\subsection*{Conventions}
$C,c>0$ are absolute constants that may change from line to line, unless they are named. The constant $c$ has nothing to do with the index $c$ of $d_c$ and $D_c$, for which a face has degree $2c$. In Section \ref{sec:two} they may depend on $\de$. A sequence is \emph{$1$-free} if it has no entry for faces of degree $2$. Sections \ref{sec:disc} to \ref{sec:all} treat $1$-free $\dd$, and Section \ref{sec:two} adds the faces of degree $2$.

\section{Discs, forests and peeling}\label{sec:disc}

\subsection*{Discs}
Let $p\ge0$ and let $D=(D_c)_{c\ge2}$ be $1$-free. A \emph{disc} $(p,D)$ is a rooted plane map whose root face has degree $2p$ and whose other faces have the statistics $D$, that is, $D_c$ of them have degree $2c$. The root face is the outside of the disc, and its edge sides are the \emph{boundary}. The boundary need not be a simple curve. For $p=0$ only the map with one vertex and no edge is allowed, with $D=0$. Put
\begin{equation}\label{par}
N=\sum_cc\,D_c,\qquad\edges=N+p,\qquad L=\edges-\abs D .
\end{equation}
The disc has $\edges$ edges and, by Euler's formula, $L+1$ vertices. As $D$ is $1$-free, $\abs D\le N/2$, so
\begin{equation}\label{Lbig}
L\ge\edges/2 .
\end{equation}
Let $W(p,D)$ be the number of discs, and $Z(p,D)=(L+1)W(p,D)$ the number of discs with a marked vertex.

\subsection*{Forests}
Let $F(p,D)$ be the number of ordered forests of $p$ plane trees with $D_c$ vertices with $c$ children for every $c$, and no other inner vertices. Such a forest has $\edges$ vertices and $L$ leaves. Let
\[\mu(p,D)=\frac{\edges!}{L!\,\prod_cD_c!}\]
be the number of sequences of $\edges$ integers with $L$ zeros and $D_c$ entries $c$ for every $c$. By the cycle lemma of Dvoretzky and Motzkin,
\begin{equation}\label{cyc}
F(p,D)=\frac p{\edges}\,\mu(p,D)\qquad(p\ge1).
\end{equation}
Moreover $F(0,0)=1$, and $F(0,D)=0$ for $D\ne0$.

\begin{lemma}\label{count}
With $w(D)=\prod_c\binom{2c-1}c^{D_c}$ we have
\begin{equation}\label{Z}
Z(p,D)=\binom{2p}p\,w(D)\,F(p,D).
\end{equation}
\end{lemma}
\begin{proof}
The case $p=0$ is trivial. Let $p\ge1$. In a map with even face degrees the distances of two neighbours to a marked vertex $v$ differ by exactly $1$. Call a rooted map with a marked vertex $v$ \emph{negative} if the head of the root is closer to $v$ than its tail. By the bijection between pointed bipartite maps and labelled trees \cite{BDG,JS}, as stated in \cite[Section 2.2]{A}, negative maps correspond to labelled plane trees. The root vertex of the tree stands for the face to the right of the root, and a vertex with $c\ge1$ children for a face of degree $2c$. The labels around a vertex with $c$ children form a bridge of length $c$ with steps at least $-1$. There are $\binom{2c-1}c$ of them, independently for each inner vertex. If the root vertex has $p$ children and is removed, a forest counted by $F(p,D)$ remains. So the number of negative objects with root face of degree $2p$ and other faces $D$ is $\binom{2p-1}p\,w(D)\,F(p,D)$.

Going once around the root face, the distance to $v$ changes by $\pm1$ at each of the $2p$ edge sides and returns to its first value. So exactly $p$ of the $2p$ possible roots on this face are negative. Counting the pairs of an object and a second root on its root face in two ways, we get that $Z(p,D)$ is twice the number of negative objects. Finally $2\binom{2p-1}p=\binom{2p}p$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1,every node/.style={font=\small}]
\begin{scope}
\fill[gray!25] (0,0) circle (1.75);
\fill[white] (-0.641,-1.628) .. controls (-1.1,-0.35) and (1.1,-0.35) .. (0.641,-1.628) arc (-68.5:-111.5:1.75);
\draw[thick] (0.641,-1.628) arc (-68.5:248.5:1.75);
\draw[thick] (-0.641,-1.628) .. controls (-1.1,-0.35) and (1.1,-0.35) .. (0.641,-1.628);
\draw[very thick,dashed] (-0.641,-1.628) arc (-111.5:-68.5:1.75);
\fill (-0.641,-1.628) circle (1.6pt) (0.641,-1.628) circle (1.6pt);
\fill (0.5,0.75) circle (2pt) node[right] {$v$};
\node at (0,-1.15) {$2c$};
\node at (0,0.1) {$(p+c-1,\,D-e_c)$};
\node at (0,-2.02) {peeled edge};
\node at (0,-2.6) {(a) a new face of degree $2c$};
\end{scope}
\begin{scope}[xshift=7.2cm]
\fill[gray!25] (-1.55,0) circle (0.95);
\draw[thick] (-1.55,0) circle (0.95);
\fill[gray!25] (1.75,0) circle (1.25);
\draw[thick] (1.75,0) circle (1.25);
\draw[very thick,dashed] (-0.6,0) -- (0.5,0);
\fill (-0.6,0) circle (1.6pt) (0.5,0) circle (1.6pt);
\node at (-1.55,0) {$(j,D^1)$};
\node at (1.75,-0.2) {$(p',D-D^1)$};
\fill (1.75,0.55) circle (2pt) node[right] {$v$};
\node at (-0.05,-0.6) {peeled};
\node at (-0.05,-0.98) {edge};
\node at (0,-2.6) {(b) a bridge, with $j+p'=p-1$};
\end{scope}
\end{tikzpicture}
\caption{The two peeling steps of a disc $(p,D)$ with marked vertex $v$. Grey: what is still unexplored after the step. The boundary face is outside. In (b) the part without $v$ is discarded; it can be on either side of the peeled edge.}\label{fig}
\end{figure}

\subsection*{Peeling}
Take a disc $(p,D)$ with a marked vertex $v$ and $p\ge1$, and an edge side on its boundary. On the other side of this edge there is one of the following (Figure \ref{fig}).
\begin{itemize}
\item[(a)] \emph{An inner face} of degree $2c$. Removing the edge gives a disc $(p+c-1,D-e_c)$, where $e_c$ is the statistics of a single face of degree $2c$.
\item[(b)] \emph{Again the boundary face.} Then the edge is a bridge. Removing it gives two discs with disjoint vertex sets, $(j,D^1)$ and $(p',D-D^1)$, with $p'=p-1-j$ and $0\le j\le p-1$. Here $(p',D-D^1)$ is the one that contains $v$; it can be on either side of the edge.
\end{itemize}
Both operations can be inverted. We choose the edge and the roots of the new discs by rules that depend only on the part explored so far. So, if we start from a uniform disc with a uniform marked vertex, the new disc that contains $v$ is, given its parameters, again uniform with a uniform marked vertex. The steps have the probabilities
\begin{equation}\label{steps}
P(c)=\frac{Z(p+c-1,D-e_c)}{Z(p,D)},\qquad P(j,D^1)=\frac{2\,W(j,D^1)\,Z(p',D-D^1)}{Z(p,D)} .
\end{equation}
In (a) the number $\edges$ of edges drops by $1$, in (b) by at least $1$. So the chain $X_t=(P_t,D_t)$ of the parameters ends, and it ends at $(0,0)$. We write $\edges_t$ for the number of edges at time $t$.

\section{Layers}

Let $M$ be uniform in $\MM_\dd$ with $\dd$ $1$-free, so $n\ge2$. Let $f_0$ be its root face, of degree $2c_0$, and let $v$ be a uniform vertex. Given $c_0$, the map $M$ with $v$ is a uniform disc $(c_0,\dd-e_{c_0})$ with a uniform marked vertex, and $\edges_0=n$.

We peel towards $v$ and keep labels. The face $f_0$ has label $0$. Each boundary edge side of the current disc carries the label of the explored face that lies there. \emph{Phase} $h=0,1,2,\dots$: as long as the disc has boundary edge sides with label $h$, peel one of them, chosen by a fixed rule that depends only on the explored part. A face found in phase $h$ gets the label $h+1$. By induction, at the start of phase $h$ all boundary edge sides have label $h$. A new face is adjacent in the dual to an explored face whose label is smaller by one. So the label of a face $f$ is at least $\dist^\dagger(f_0,f)$.

Let $H(v)$ be the number of phases. We claim
\begin{equation}\label{dist}
\dist^\dagger(f_0,f)\le H(v)\qquad\text{for every face }f\text{ incident to }v .
\end{equation}
For $f=f_0$ this is trivial. A face $f\ne f_0$ incident to $v$ stays in the disc of $v$ until it is found: in (b) the bridge is not on the boundary of $f$, and the two discs have disjoint vertex sets. The last disc has no faces, so $f$ is found in some phase $h\le H(v)-1$.

\begin{lemma}\label{layers}
With
\begin{equation}\label{A}
A_t=\min\Bigl(1,\frac{1+\abs{P_{t+1}-P_t}}{P_t}\Bigr)
\end{equation}
we have $H(v)\le2\sum_tA_t$, where the sum is over all steps $t$.
\end{lemma}
\begin{proof}
We show that each phase contributes at least $\frac12$ to the sum. Let the phase start with half-perimeter $P^0$. If some $A_t=1$ in the phase, we are done. Otherwise $A_t=(1+\abs{P_{t+1}-P_t})/P_t$ for all its steps.

Let first $P_t\le2P^0$ for all steps $t$ of the phase. In the phase all $2P^0$ old boundary edge sides disappear. A step removes one edge side in case (a), and $2(j+1)=2\abs{P_{t+1}-P_t}$ in case (b), so at most $2(1+\abs{P_{t+1}-P_t})$ in both cases. Hence $\sum(1+\abs{P_{t+1}-P_t})\ge P^0$ and $\sum A_t\ge P^0/(2P^0)=\frac12$.

Now let $P_t>2P^0$ for some step of the phase. Up to the first such time the changes satisfy $\sum\abs{P_{t+1}-P_t}\ge P^0$, and each of these steps starts from $P_t\le2P^0$. So again $\sum A_t\ge\frac12$.
\end{proof}

\section{The base chain and its killing rate}

For $p\ge1$ put
\begin{equation}\label{h}
h(p,D)=\binom{2p}p4^{-p}\,\frac p{\edges},\qquad\text{so that}\qquad Z(p,D)=w(D)\,4^p\,\mu(p,D)\,h(p,D)
\end{equation}
by \eqref{cyc} and \eqref{Z}. Define, with $p'=p-1-j$,
\begin{align}
Q(c)&=\frac{D_c}{\edges}\,\psi(c),\qquad\psi(c)=\frac{4^{c-1}}{\binom{2c-1}c},\label{Q1}\\
Q(j,D^1)&=\frac{2\,W(j,D^1)\,w(D-D^1)\,4^{p'}\mu(p',D-D^1)}{w(D)\,4^p\mu(p,D)} .\label{Q2}
\end{align}
We have $\mu(p+c-1,D-e_c)=\mu(p,D)\,D_c/\edges$, since $L$ does not change in case (a). So \eqref{steps} and \eqref{h} give, for steps $x\to y$ between states with half-perimeter at least $1$,
\begin{equation}\label{doob}
P(x,y)=Q(x,y)\,\frac{h(y)}{h(x)} .
\end{equation}
Thus $P$ is the Doob transform of $Q$ with the function $h$, up to the time when $p=0$ is reached. We call the following number the \emph{killing rate} of $Q$; it is a lower bound for the probability that $Q$ is killed in one step, as explained below:
\begin{equation}\label{kdef}
\ka(p,D)=1-\sum_cQ(c)-\sum_{j=0}^{p-1}\sum_{D^1\le D}Q(j,D^1).
\end{equation}
The sum contains the terms with $j=p-1$, that is $p'=0$, where \eqref{Q2} is used as a formula with $\mu(0,D-D^1)\ge0$ for every $D^1$. They do not lead to a state of the base chain $Q$, which lives on $p\ge1$. So the true probability that $Q$ is killed in $(p,D)$ is at least $\ka(p,D)$.

\begin{lemma}[killing rate]\label{kill}
Let $T_p(s)=\sum_{j\ge p}\binom{2j}j(s/4)^j$. For $p\ge1$
\begin{equation}\label{kappa}
\ka(p,D)=\frac12\int_0^1T_p(s)\Bigl[\frac p{\edges}+\sum_c\frac{c\,D_c}{\edges}\bigl(1-s^{c-1}\bigr)\Bigr]ds .
\end{equation}
In particular $\ka\ge0$, and $Q$ is sub-Markov.
\end{lemma}
\begin{proof}
\emph{Generating functions.} Take variables $z$ and $y_c$ for finitely many $c\ge2$, and let $R=R(z,y)$ be the solution of
\[R=z+\sum_cy_cR^c\]
with $R=0$ at $z=0$. For small positive $z,y$ it is analytic, and increasing in $z$. Write $y^D=\prod_cy_c^{D_c}$ and $R'=\partial R/\partial z$. In the following sums $L$ is the number in \eqref{par}. Then $\sum_DF(p,D)z^Ly^D=R^p$. In $R^pR'=(R^{p+1})'/(p+1)$ the coefficient of $z^Ly^D$ is
\[\frac{L+1}{p+1}\,F(p+1,D)=\frac{L+1}{p+1}\cdot\frac{p+1}{\edges+1}\cdot\frac{(\edges+1)!}{(L+1)!\prod_cD_c!}=\mu(p,D),\]
so
\begin{equation}\label{gen}
\sum_D\mu(p,D)\,z^Ly^D=R^pR'\qquad(p\ge0).
\end{equation}
Let $L_1$ be the number \eqref{par} for $(j,D^1)$. By \eqref{Z}, $W(j,D^1)=\binom{2j}jw(D^1)F(j,D^1)/(L_1+1)$. Hence
\begin{equation}\label{Wj}
\sum_{D^1}\frac{W(j,D^1)}{w(D^1)}\,z^{L_1+1}y^{D^1}=\binom{2j}j\int_0^zR(u)^j\,du=:W_j(z).
\end{equation}

\emph{Summation.} In case (b) we have $L=(L_1+1)+L_2$, where $L_2$ belongs to $(p',D-D^1)$. We multiply \eqref{kdef} by $\mu(p,D)z^Ly^D$ and sum over $D$. The coefficient of $z^Ly^D$ in $y_cR^{p+c-1}R'$ is $\mu(p+c-1,D-e_c)=\mu(p,D)D_c/\edges$. With $x_c=y_cR^{c-1}$ and $4^{p'-p}=4^{-(j+1)}$,
\begin{equation}\label{sumk}
\sum_D\ka(p,D)\,\mu(p,D)\,z^Ly^D=R^pR'\Bigl[1-\sum_c\psi(c)\,x_c-\sum_{j<p}\frac{2\,W_j(z)}{(4R)^{j+1}}\Bigr].
\end{equation}

\emph{The bracket.} In \eqref{Wj} substitute $u=r-\sum_cy_cr^c$ with $r=R(u)$, and then $r=R(z)s$. This gives
\[\frac{W_j(z)}{R^{j+1}}=\binom{2j}j\int_0^1s^j\Bigl(1-\sum_cc\,x_cs^{c-1}\Bigr)ds .\]
So with $S_p(s)=\sum_{j<p}\binom{2j}j(s/4)^j$ the last sum in \eqref{sumk} is $\frac12\int_0^1S_p(s)(1-\sum_cc\,x_cs^{c-1})\,ds$. Further
\[\frac12\int_0^1(1-s)^{-1/2}ds=1,\qquad\frac c2\int_0^1s^{c-1}(1-s)^{-1/2}ds=\frac c2\,\mathrm B\bigl(c,\tfrac12\bigr)=\psi(c).\]
As $S_p+T_p=(1-s)^{-1/2}$, the bracket in \eqref{sumk} equals
\[\frac12\int_0^1T_p(s)\Bigl(1-\sum_cc\,x_cs^{c-1}\Bigr)ds .\]

\emph{Coefficients.} We compare the coefficients of $z^Ly^D$ in \eqref{sumk}. As above, $x_cR^pR'=y_cR^{p+c-1}R'$ has the coefficient $\mu(p,D)D_c/\edges$. Dividing by $\mu(p,D)$, we get
\[\ka(p,D)=\frac12\int_0^1T_p(s)\Bigl(1-\sum_c\frac{c\,D_c}{\edges}\,s^{c-1}\Bigr)ds,\]
and \eqref{kappa} follows from $1=p/\edges+\sum_cc\,D_c/\edges$.
\end{proof}

We measure the size of $\ka$ by
\begin{equation}\label{tau}
\tau=\tau(p,D)=\frac p{\edges}+\sum_c\frac{c\,D_c}{\edges}\min\Bigl(1,\frac cp\Bigr).
\end{equation}
Then $\tau\le1$ and
\begin{equation}\label{taulow}
\tau\ge\frac p{\edges},\qquad\tau\ge\frac1{2p}.
\end{equation}
For the second bound: if $N\ge\edges/2$, the sum in \eqref{tau} is at least $\frac12\min(1,2/p)\ge1/(2p)$, since $c\ge2$. If $N<\edges/2$, then $p/\edges>\frac12$.

\begin{lemma}\label{klow}
$\ka\ge c\,\tau/\sqrt p$ for all states with $p\ge1$.
\end{lemma}
\begin{proof}
We use $\binom{2j}j4^{-j}\ge1/(2\sqrt j)$ for $j\ge1$. Let $p\ge2$ and $s\in[1-\frac1p,1-\frac1{2p}]$. Then $s^{2p}\ge(1-\frac1p)^{2p}\ge\frac1{16}$, so
\[T_p(s)\ge\sum_{j=p}^{2p}\frac{s^j}{2\sqrt j}\ge\frac{p+1}{32\sqrt{2p}}\ge c\sqrt p .\]
Moreover, for $c\ge2$,
\[1-s^{c-1}\ge1-\Bigl(1-\frac1{2p}\Bigr)^{c-1}\ge1-e^{-(c-1)/(2p)}\ge\frac{1-e^{-1}}4\min\Bigl(1,\frac cp\Bigr),\]
since $1-e^{-x}\ge(1-e^{-1})\min(1,x)$ and $(c-1)/(2p)\ge c/(4p)$. So the bracket in \eqref{kappa} is at least a constant times $\tau$ on this interval, which has length $1/(2p)$. This gives the claim. For $p=1$ we have $\tau=1$. For $s\in[\frac12,\frac34]$ we have $T_1(s)\ge s/2\ge\frac14$ and $1-s^{c-1}\ge\frac14$, so $\ka$ is at least an absolute constant.
\end{proof}

\section{The mean relative change in one step}

Let $g(p,D)=\E[A_t\mid X_t=(p,D)]$ for the chain $P$, with $A_t$ from \eqref{A}.

\begin{lemma}\label{gup}
$g\le C\sqrt{\tau/p}$ for all states with $p\ge1$.
\end{lemma}

For $p=1$ this holds since $g\le1$ and $\tau=1$. Let $p\ge2$ from now on, so $\edges\ge2$ and $\edges/(\edges-1)\le2$. We treat the two kinds of steps separately.

\subsection*{New faces}
In case (a), $A_t=\min(1,c/p)$. By \eqref{doob}, \eqref{h} and \eqref{Q1},
\[P(c)=\frac{D_c}{\edges-1}\,\psi(c)\,\frac{r(p+c-1)}{r(p)},\qquad r(q)=q\binom{2q}q4^{-q}.\]
Here $\frac12\sqrt q\le r(q)\le\sqrt{q/\pi}$ and $\psi(c)=\frac12\,4^c/\binom{2c}c\le\sqrt c$. The quotient of the values of $r$ is at most $C$ for $c\le p$ and at most $C\sqrt{c/p}$ for $c>p$. So the contribution of the new faces to $g$ is at most
\[C\sum_{c\le p}\frac{c\,D_c}{\edges}\cdot\frac{\sqrt c}p+C\sum_{c>p}\frac{c\,D_c}{\edges}\cdot\frac1{\sqrt p}.\]
The second sum is at most $\tau/\sqrt p\le\sqrt{\tau/p}$, as $\tau\le1$. By the Cauchy--Schwarz inequality and $\sum_ccD_c\le\edges$, the first sum is at most
\[\frac1p\Bigl(\sum_{c\le p}\frac{c^2D_c}{\edges}\Bigr)^{1/2}\le\frac1p\,(p\,\tau)^{1/2}=\sqrt{\tau/p}.\]

\subsection*{Discarded parts}
In case (b), $A_t=\min(1,(j+2)/p)$. By \eqref{steps} and \eqref{Z}, the probability of a given $j$, summed over $D^1$, is
\[P(j)=2\,\frac{\binom{2j}j\binom{2p'}{p'}}{\binom{2p}p}\cdot\frac1{F(p,D)}\sum_{D^1}\frac{F(j,D^1)\,F(p',D-D^1)}{L_1+1}.\]
The sum over $D^1$ counts forests of $p-1$ trees with statistics $D$, each with the weight $1/(1+\text{number of leaves in the first }j\text{ trees})$. Let $\Efor$ be the expectation for a uniform forest of this kind, and $L_j$ the number of leaves in its first $j$ trees. By \eqref{cyc},
\[\frac{F(p-1,D)}{F(p,D)}=\frac{(p-1)\,L}{p\,(\edges-1)}\le1 .\]
Indeed, $L\le\edges-1$ if $D\ne0$, and for $D=0$ we have $L=\edges=p$. So
\begin{equation}\label{Pj}
P(j)\le2\,\beta_j\,\epsilon_j,\qquad\beta_j=\frac{\binom{2j}j\binom{2p'}{p'}}{\binom{2p}p}\le\frac{C\sqrt p}{\sqrt{j+1}\,\sqrt{p-j}},\qquad\epsilon_j=\Efor\Bigl[\frac1{1+L_j}\Bigr].
\end{equation}
Each tree has a leaf, so $\epsilon_j\le1/(j+1)$.

\begin{lemma}\label{forest}
Let $p\ge2$ and $\ro=p\,\tau(p,D)$. Then $\epsilon_j\le C\ro/j^2$ for $1\le j\le p-1$.
\end{lemma}

\begin{proof}[Proof of Lemma \ref{gup} from Lemma \ref{forest}]
It remains to sum over $j$. Note that $\ro\ge\frac12$ by \eqref{taulow}.

$j=0$: here $\beta_0\le C$ and $A_t\le2/p$, so the contribution is at most $C/p\le C\sqrt{\tau/p}$ by \eqref{taulow}.

$1\le j\le p/2$: here $\beta_j\le C/\sqrt j$ and $A_t\le3j/p$. The contribution is at most
\[\frac Cp\sum_{j\ge1}\sqrt j\,\min\Bigl(\frac1j,\frac\ro{j^2}\Bigr)\le\frac Cp\,\sqrt\ro=C\sqrt{\tau/p},\]
where we split the sum at $j=\ro$.

$p/2<j\le p-1$: here $\epsilon_j\le C\ro/p^2=C\tau/p$ and $\sum_j\beta_j\le C\sum_{j<p}(p-j)^{-1/2}\le C\sqrt p$. The contribution is at most $C\tau/\sqrt p\le C\sqrt{\tau/p}$.
\end{proof}

\subsection*{Proof of Lemma \ref{forest}}
Let $T$ be the number of vertices in the first $j$ trees. All inner vertices have at least two children, so $L_j\ge T/2$ and
\begin{equation}\label{eT}
\epsilon_j\le2\,\Efor[1/T].
\end{equation}

\emph{Forests and sequences.} The forest has $\edges-1$ vertices and $L-1$ leaves. Let $x_1,\dots,x_{\edges-1}$ be the numbers of children in depth-first order, and $S_s=\sum_{i\le s}(x_i-1)$. Then $T$ is the first time with $S=-j$, and $S_{\edges-1}=-(p-1)$. Let $\Pseq$ be the law of a uniformly random arrangement of the same multiset ($L-1$ zeros and $D_c$ entries $c$). Under $\Pseq$ the time $T$ is finite too, since $S$ goes down by steps of $1$ only and ends at $-(p-1)\le-j$. By the cycle lemma, for $j<p-1$ and $s<\edges-1$,
\[\Pfor(T=s)=\Pseq(T=s)\,\frac{(p-1-j)(\edges-1)}{(p-1)(\edges-1-s)},\]
and this is at most $2\,\Pseq(T=s)$ for $s\le(\edges-1)/2$. If $j=p-1$, then $T=\edges-1$ under $\Pfor$. In this case, and in general for $T>(\edges-1)/2$, we use
\[\frac1T\le\frac2{\edges-1}\le\frac4\edges\le\frac{4p^2}{\edges\,j^2}\le\frac{4\ro}{j^2},\]
since $\tau\ge p/\edges$. Therefore
\begin{equation}\label{forseq}
\Efor[1/T]\le2\,\Eseq[1/T]+\frac{4\ro}{j^2},
\end{equation}
and it remains to bound $\Eseq[1/T]$.

\emph{Step 1: exponential moments.} We claim that for $1/p\le\la\le1$ and integers $0\le s\le\edges-1$
\begin{equation}\label{expm}
\Eseq\,e^{-\la S_s}\le\exp\bigl(9\,s\,\la^2\ro\bigr).
\end{equation}
By Hoeffding's comparison \cite[Theorem 4]{H}, the expectation of a convex function of a sum drawn without replacement is at most the one for drawing with replacement. So it is enough to show that $\E e^{-\la(x-1)}\le1+9\la^2\ro$ for a single uniformly chosen entry $x$. Let $\theta=\E x=N/(\edges-1)$. Then
\[1-\theta=\frac{p-1}{\edges-1}\le\frac p\edges,\qquad0\le\theta\le1 .\]
We use $e^{-u}\le1-u+\min(u,u^2)$ for $u\ge0$, and $e^\la\le1+\la+\la^2\le3$. With $b=\E\min(\la x,\la^2x^2)$,
\begin{equation}\label{onestep}
\E e^{-\la(x-1)}\le(1+\la+\la^2)(1-\la\theta)+3b\le1+\la\,\frac p\edges+\la^2+3b .
\end{equation}
Each term is at most a multiple of $\la^2\ro$. Since $\la p\ge1$ and $\ro\ge p^2/\edges$, we have $\la p/\edges\le\la^2p^2/\edges\le\la^2\ro$. Since $\ro\ge\frac12$, we have $\la^2\le2\la^2\ro$. Since $\la p\ge1$, we have $\min(1,\la c)\le\la p\min(1,c/p)$, and so
\[b=\sum_c\frac{D_c}{\edges-1}\,\la c\,\min(1,\la c)\le2\la^2p\sum_c\frac{c\,D_c}\edges\min\Bigl(1,\frac cp\Bigr)\le2\la^2\ro .\]
The sum of the three terms is at most $(1+2+6)\la^2\ro$. This proves \eqref{expm}.

\emph{Step 2: tail of $T$.} For $\la$ and $s$ as in Step 1,
\begin{equation}\label{tailT}
\Pseq(T\le s)\le\exp\bigl(-\la j+9\,s\,\la^2\ro\bigr).
\end{equation}
Indeed, given $T=t\le s$ and the first $t$ entries, the rest is a uniform arrangement whose steps $x_i-1$ have the sum $-(p-1)+j\le0$. So the conditional mean of $S_s-S_T$ is at most $0$, and by Jensen's inequality the conditional mean of $e^{-\la(S_s-S_T)}$ is at least $1$. As $S_T=-j$, we get $\Eseq e^{-\la S_s}\ge e^{\la j}\,\Pseq(T\le s)$, and \eqref{expm} gives the claim.

\emph{Step 3: summation.} For $i\ge0$ put $s_i=2^{-i}j^2/\ro$. As $\ro\ge p^2/\edges$ and $j\le p-1$,
\[s_i\le\edges\,\frac{(p-1)^2}{p^2}\le\edges-1,\]
because $\edges(2p-1)/p^2\ge(2p-1)/p\ge1$. So \eqref{tailT} can be used with the integer part of $s_i$. Let $1\le a\le j$ and $\la=a/j$. Then $1/p\le\la\le1$ and
\[\Pseq(T\le s_i)\le\exp\bigl(-a+9a^2\,2^{-i}\bigr).\]
If $2^i\ge18$, we choose $a=\min(j,2^i/18)$, and the right side is at most $e^{-a/2}$.

On $\{T>s_0\}$ we have $1/T<\ro/j^2$. On $\{s_{i+1}<T\le s_i\}$ we have $1/T\le2^{i+1}\ro/j^2$. Hence
\begin{equation}\label{dyadic}
\Eseq[1/T]\le\frac\ro{j^2}\Bigl[1+\sum_{2^i<18}2^{i+1}+\sum_{i\ge0}2^{i+1}e^{-2^i/36}+\sideset{}{'}\sum_i2^{i+1}e^{-j/2}\Bigr].
\end{equation}
Here $\sum'$ is over those $i$ for which $\{T\le s_i\}$ is possible. As $T\ge j$, this needs $2^i\le j/\ro\le2j$. So $\sum'\le8j\,e^{-j/2}\le C$, and the bracket is at most an absolute constant. With \eqref{eT} and \eqref{forseq} this proves Lemma \ref{forest}, and so Lemma \ref{gup}.\qed

\subsection*{Comparison with the killing rate}
By Lemmas \ref{klow} and \ref{gup}, $g\le C\sqrt{\tau/p}=C\tau^{-1/2}\cdot\tau/\sqrt p\le C\tau^{-1/2}\ka$. With \eqref{taulow},
\begin{equation}\label{comp}
g\le B\,\ka,\qquad B=C\min\Bigl(\sqrt p,\sqrt{\edges/p}\Bigr)\le C\,\edges^{1/4}.
\end{equation}
This holds for all states with $p\ge1$, with an absolute constant $C$.

\section{The expected number of layers, scale by scale}

For $k\ge0$ let $U_k=\sum_tA_t$, where the sum is over the steps $t$ with $2^k\le\edges_t<2^{k+1}$.

\begin{lemma}\label{scale}
There are absolute constants $C,C'$ such that for every starting state and every $k\ge0$
\[\E[U_k]\le C\,2^{k/4}\qquad\text{and}\qquad\PP\bigl(U_k\ge C'\,2^{k/4}q\bigr)\le2^{-q}\quad\text{for all integers }q\ge1 .\]
\end{lemma}
\begin{proof}
For $0\le i\le k$ let $S=S_{i,k}$ be the set of states with $2^i\le p<2^{i+1}$ and $2^k\le\edges<2^{k+1}$. These sets cover all states that count for $U_k$, as $1\le p\le\edges$. Let $y_0$ be the first state that the chain visits in $S$, and let $G_Q(y_0,y)$ be the expected number of visits of $Q$ to $y$ from $y_0$. By \eqref{doob} the same number for $P$ is $G_Q(y_0,y)\,h(y)/h(y_0)$.

On $S$ the function $h$ varies by at most a factor $4$. Indeed, $h$ is $p/\edges$ times a number in $[\frac1{2\sqrt p},\frac1{\sqrt{\pi p}}]$, so the factor is at most $\sqrt2\cdot2\cdot2/\sqrt\pi<4$. Let $B_S$ be the supremum of $B$ on $S$. By \eqref{comp},
\[\E\Bigl[\sum_{t:\,X_t\in S}A_t\Bigr]\le4\sup_{y_0\in S}\sum_{y\in S}G_Q(y_0,y)\,g(y)\le4B_S\sup_{y_0\in S}\sum_yG_Q(y_0,y)\,\ka(y)\le4B_S .\]
In the last step, $\sum_yG_Q(y_0,y)\ka(y)$ is at most the probability that $Q$ is ever killed. Moreover $B_S\le C\min(2^{i/2},2^{(k-i)/2})$, and the sum over $0\le i\le k$ is at most $C2^{k/4}$. This proves the first claim.

Let $E_0=C2^{k/4}$ be this bound, with $C\ge1$. By Markov's inequality, $U_k\ge2E_0$ has probability at most $\frac12$ from every state. Each $A_t$ is at most $1$. So when the sum first reaches $2E_0$, it is at most $2E_0+1$, and we start again from the next state. Hence $\PP(U_k\ge q(2E_0+1))\le2^{-q}$, and $2E_0+1\le(2C+1)2^{k/4}$.
\end{proof}

By \eqref{dist}, Lemma \ref{layers} and $H(v)\le2\sum_kU_k$, this already gives $\E H(v)\le Cn^{1/4}$ for a uniform vertex $v$.

\section{All faces at once, without a logarithm}\label{sec:all}

Now we consider the explorations towards all vertices $v$ of the same map $M$, and write $U_k(v)$ and $\edges_t(v)$ for the quantities above. The peeling rule depends only on the explored part. So the explorations towards $v$ and $w$ coincide as long as $v$ and $w$ are in the same disc.

\begin{lemma}\label{all}
Let $v^*$ be a uniform vertex of $M$. For all $x\ge0$ and $k\ge0$
\[\PP\bigl(\text{there is a vertex }v\text{ with }U_k(v)>x+1\bigr)\le2^{1-k}(n+1)\,\PP\bigl(U_k(v^*)>x\bigr).\]
\end{lemma}
\begin{proof}
Let $U_k(v)>x+1$, and let $t$ be the last time with $\edges_t(v)\ge2^k$. Since $\edges_t(v)$ decreases in $t$ and some step counts for $U_k(v)$, the step $t$ counts too. As $A_t\le1$, the sum over the earlier steps that count is larger than $x$. All vertices $w$ of the disc at time $t$ have the same exploration up to time $t$, so $U_k(w)>x$ for them. By \eqref{Lbig} this disc has $L+1>\edges_t(v)/2\ge2^{k-1}$ vertices. So, if there is such a $v$, then at least $2^{k-1}$ vertices $w$ have $U_k(w)>x$. The map has at most $n+1$ vertices, so the expected number of vertices $w$ with $U_k(w)>x$ is at most $(n+1)\PP(U_k(v^*)>x)$. The claim follows from Markov's inequality.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main} for $1$-free $\dd$]
For $2^k\le n$ put $q_k=\lceil K+2\log_2(2n/2^k)\rceil$. Lemma \ref{scale} holds for every starting state, so for every $c_0$. Together with Lemma \ref{all} for $x=C'2^{k/4}q_k$ it gives
\[\PP\bigl(\exists v:\ U_k(v)>C'2^{k/4}q_k+1\bigr)\le2^{1-k}(n+1)\,2^{-K}\Bigl(\frac{2^k}{2n}\Bigr)^2\le2^{-K}\,\frac{2^k}n .\]
The sum over all $k$ with $2^k\le n$ is at most $2\cdot2^{-K}$. Outside this event, all vertices $v$ satisfy, by Lemma \ref{layers},
\begin{equation}\label{Hall}
H(v)\le2\sum_kU_k(v)\le C\sum_{2^k\le n}2^{k/4}\Bigl(K+1+2\log_2\frac{2n}{2^k}\Bigr)\le C\,(K+1)\,n^{1/4}.
\end{equation}
Every face is incident to some vertex. So by \eqref{dist} every face is within this dual distance of $f_0$, and $\diam(\dM)\le2C(K+1)n^{1/4}$. As $K+1\le2K$, we have shown
\begin{equation}\label{free}
\PP\bigl(\diam(\dM)>C_1Kn^{1/4}\bigr)\le2\cdot2^{-K}\qquad(K\ge1)
\end{equation}
with an absolute constant $C_1\ge1$. Replacing $K$ by $K/C_1$ for $K\ge C_1$, and taking the constant in front large enough for $K<C_1$, we get the theorem for $1$-free $\dd$.
\end{proof}

\section{Vertices of degree \texorpdfstring{$2$}{2} in the dual}\label{sec:two}

Let now $0<d_1\le\de n$. Let $\dd'$ be $\dd$ with $d_1$ replaced by $0$, and $n'=n-d_1\ge(1-\de)n>0$.

\subsection*{Collapsing bundles}
As $n'>0$, not all faces have degree $2$, and each face of degree $2$ lies between two parallel edges. We collapse every maximal bundle of parallel edges that are separated by faces of degree $2$ to one edge. Then $M$ becomes a map $M'\in\MM_{\dd'}$. An edge $e$ of $M'$ stands for $k_e+1$ edges of $M$, and $\sum_ek_e=d_1$. The root of $M$ is one of the $k_{e_0}+1$ edges in the bundle of the root edge $e_0$ of $M'$. We split $k_{e_0}$ into the numbers of collapsed faces on the two sides of the root. So $M$ corresponds bijectively to $M'$ together with a composition of $d_1$ into $n'+1$ nonnegative parts. Hence $M'$ is uniform in $\MM_{\dd'}$, and the composition is uniform and independent of $M'$. In the dual, the edge $e^\dagger$ of $M'^\dagger$ becomes a path of $k_e+1$ edges.

\subsection*{Sums of parts}
A uniform composition of $d_1$ into $n'+1$ parts is a vector of $n'+1$ independent geometric variables $G$ with $\PP(G=k)=(1-q)q^k$, given that their sum is $d_1$. This holds for any $q\in(0,1)$, and we take $q=d_1/n\le\de$. Since $d_1+n'=n$, the sum is $d_1$ with probability
\[(1-q)\binom n{d_1}q^{d_1}(1-q)^{n-d_1}\ge\frac{1-\de}{n+1},\]
because $d_1=qn$ is the mode of the binomial law with parameters $n$ and $q$. Choose $\la=\la(\de)>0$ with $\de e^\la<1$, and let $A=(1-\de e^\la)^{-1}\ge1$. Then $\E e^{\la G}=(1-q)/(1-qe^\la)\le A$. So for any fixed set of $l$ parts and $x\ge0$
\begin{equation}\label{parts}
\PP(\text{the sum of these parts is}>x)\le\frac{n+1}{1-\de}\,A^l\,e^{-\la x}.
\end{equation}

\subsection*{Conclusion}
Let $K\ge1$, and condition on a map $M'$ with $\diam(M'^\dagger)\le Kn^{1/4}$. For each pair of vertices of $M'^\dagger$ fix one geodesic between them. Since $M'^\dagger$ has at most $n$ vertices, this gives at most $n^2$ sets of at most $Kn^{1/4}+1$ parts; the root edge accounts for two parts. We add the at most $n$ single edges, each with at most two parts. Let $x=bKn^{1/4}$. By \eqref{parts} the probability that one of these sets has a sum larger than $x$ is at most
\[(n^2+n)\,\frac{n+1}{1-\de}\,A^{Kn^{1/4}+1}\,e^{-\la bKn^{1/4}}\le Ce^{-cK},\]
if $b=b(\de)$ is large enough, for example $\la b=\log A+2$, since $n^3e^{-n^{1/4}}$ is bounded and $K\ge1$. Outside this event, two vertices of $M'^\dagger$ have distance at most $Kn^{1/4}+x$ in $\dM$. Every other vertex of $\dM$ is on one of the paths and has distance at most $x+1$ to a vertex of $M'^\dagger$. So
\begin{equation}\label{final}
\diam(\dM)\le Kn^{1/4}+x+2(x+1)\le(3+3b)\,K\,n^{1/4}.
\end{equation}
By Section \ref{sec:all} for $M'$, with $n'\le n$, the condition on $M'$ fails with probability at most $Ce^{-cK}$. So $\diam(\dM)>(3+3b)Kn^{1/4}$ has probability at most $Ce^{-cK}$ for all $K\ge1$. As before we replace $K$ by $K/(3+3b)$, and increase the constant in front to cover small $K$. This proves Theorem \ref{main}.\qed

\section{Open questions}\label{sec:open}

The following remarks are heuristic and no part of a proof.

\emph{Sequences with larger $\tau$.} At a fixed state, \eqref{comp} suggests that the number of layers spent at half-perimeter of order $p$ is at most of order $\tau^{-1/2}$.
\begin{itemize}
\item All faces of degree $4$: $\tau$ is of order $1/p+p/\edges$. It is smallest for $p$ of order $\sqrt\edges$, and this gives $\edges^{1/4}$.
\item One face with degree of order $n$: $\tau$ is of constant order for all $p$ until this face is found.
\item About $\sqrt n$ faces of degree of order $\sqrt n$: $\tau$ is of constant order for $p\le\sqrt n$.
\item A share $n^{-1/3}$ of the edges on faces of degree of order $n^{2/3}$, and all other faces of degree $4$: $\tau$ is at least of order $n^{-1/3}$, which gives at most the order $n^{1/6}$.
\end{itemize}
These are statements on the initial statistics $D$. Since $D$ changes during the exploration, they are not proved as bounds for the diameter.

\emph{Open points.}
\begin{itemize}
\item \emph{The product of the two diameters.} In \cite[Section 6.1]{A} it is asked whether $\diam(M)\diam(\dM)$ is at most of order $\sqrt n$ with high probability, if a positive proportion of the vertices of $\dM$ has degree at least $4$. Let $\sigma^2=\sum_cc^2d_c/n$. The list suggests that the diameter of the dual is at most of order $n^{1/4}/\sqrt\sigma$ if $\sigma$ is not carried by a few faces, while $\diam(M)$ should be of order $n^{1/4}\sqrt\sigma$. For a proof along our lines one would have to show that $\tau$ for the remaining statistics $D_t$ stays comparable to $\tau$ for $\dd$.
\item \emph{Lower bounds} for the diameter of the dual in terms of $\dd$.
\item \emph{The dependence of the constants on $\de$.}
\end{itemize}

\section{Numerical checks}

The following computations support the text and are no part of a proof.
\begin{itemize}
\item \emph{Exact rational arithmetic.} Formula \eqref{Z} agrees with Tutte's recursion in $106$ cases. Formula \eqref{kappa} agrees with the definition \eqref{kdef}, and the step probabilities \eqref{steps} add up to $1$, in $864$ checks.
\item \emph{Floating point, $54$ larger states} with $\edges$ up to about $9000$: $g\sqrt{p/\tau}\le1.64$, $\ka\sqrt p/\tau\ge0.059$ and $g/(\ka\,\edges^{1/4})\le6.5$.
\item \emph{Floating point, all inner faces of degree $4$}: the largest value over $p$ of $\E[\sum_tA_t]/\edges^{1/4}$ is $4.90$, $5.61$, $5.98$ and $6.23$ for $\edges=40$, $80$, $120$ and $160$. It still grows at these sizes, with shrinking increments.
\item \emph{Simulated maps.} On uniform maps with $34$ to $71$ edges, \eqref{dist} and Lemma \ref{layers} held in every case tried. For few maps per size, up to $n=10^5$ and without error bars, we computed the mean of the largest dual distance from a random face, divided by $n^{1/4}$. For all degrees equal to $4$ it was between $4.3$ and $5.5$. With $90\%$ of the edges on faces of degree $2$ it grew from $14.3$ at $n=1000$ to $23.5$ at $n=10^5$. So the simulation alone does not show that this quotient stays bounded.
\end{itemize}

\section*{Code}
The programs for the numerical checks are at \url{https://github.com/ssenge/LAIF}, folder \path{laif/dual-maps-diameter}. They need numpy and scipy.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{99}\raggedright
\bibitem{A} L. Addario-Berry, J. Bettinelli and G. Perarnau. Diameters of random plane maps. arXiv:2612.48978v1 (2026).
\bibitem{BCR} J. Bertoin, N. Curien and A. Riera. Self-similar Markov trees and scaling limits. arXiv:2407.07888 (2024).
\bibitem{BDG} J. Bouttier, P. Di Francesco and E. Guitter. Planar maps as labeled mobiles. Electron. J. Combin. 11(1), Research Paper 69 (2004).
\bibitem{B} T. Budd. The peeling process of infinite Boltzmann planar maps. Electron. J. Combin. 23(1), Paper P1.28 (2016). arXiv:1506.01590v3.
\bibitem{BC} T. Budd and N. Curien. Geometry of infinite planar maps with high degrees. Electron. J. Probab. 22, Paper No. 35 (2017). arXiv:1602.01328.
\bibitem{Cu} N. Curien. \emph{Peeling random planar maps}. \'Ecole d'\'Et\'e de Probabilit\'es de Saint-Flour XLIX -- 2019. Lecture Notes in Mathematics 2335, Springer (2023).
\bibitem{H} W. Hoeffding. Probability inequalities for sums of bounded random variables. J. Amer. Statist. Assoc. 58 (1963).
\bibitem{JS} S. Janson and S. \"O. Stef\'ansson. Scaling limits of random planar maps with a unique large face. Ann. Probab. 43(3), 1045--1081 (2015).
\bibitem{Ka} E. Kammerer. Scaling limit of first-passage percolation geodesics on planar maps. J. Lond. Math. Soc. (2) 112(4), Paper No. e70312 (2025). arXiv:2412.02666.
\bibitem{Kb} E. Kammerer. On large $3/2$-stable maps. Ann. Inst. Henri Poincar\'e Probab. Stat. 61(3), 1566--1602 (2025).
\end{thebibliography}
\end{document}